\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[width=161mm,height=239mm,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The Schroeder--Bernstein problem for Banach spaces with unconditional bases},
  pdfauthor={Samir Hamad},pdfsubject={Functional analysis}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\K}{\mathbb K}
\newcommand{\N}{\mathbb N}
\newcommand{\I}{\mathcal I}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ran}{ran}
\newcommand{\embc}{\mathrel{\overset{c}{\hookrightarrow}}}
\allowdisplaybreaks[2]
\title[Schr\"oder--Bernstein and unconditional bases]{The Schr\"oder--Bernstein
problem for Banach spaces with unconditional bases}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 28, 2026}

\begin{document}
\raggedbottom

\begin{abstract}
We construct a family of separable Banach spaces with normalized
$1$-unconditional bases, indexed by subsets of the integers greater
than one. Each space embeds complementably in every other with
uniform bounds. Two members are isomorphic exactly when their index
sets have finite symmetric difference. For distinct indices giving
isomorphic spaces the Banach--Mazur distance is the largest integer in that
difference. The construction works over both the real and the complex
fields. We use a convexification of Gowers' unconditional space to
reduce an isomorphism to a pair of operators on Hilbert spaces.
Tests at separated cardinalities impose several weighted estimates
on the same pair. The lower bound on the distance follows from a
one-dimensional discrepancy between kernel and cokernel.
\end{abstract}

\maketitle

\section{Introduction}

Write $X\embc Y$ if there are bounded linear maps $J:X\to Y$
and $R:Y\to X$ with $RJ=I_X$. In this case $JR$ is a projection
onto $JX$. The Schr\"oder--Bernstein problem asks whether
$X\embc Y$ and $Y\embc X$ imply $X\simeq Y$. Gowers
\cite{Gsb} gave a negative answer. Ferenczi and Galego \cite{FG}
constructed a continuum of pairwise non-isomorphic separable spaces
which embed complementably in one another. They asked in
\cite[Section~1.1]{FG}
whether every Banach space with an unconditional basis has the
Schr\"oder--Bernstein property.

Put $\I=\{2,3,\ldots\}$ and let $\K$ be $\mathbb R$ or $\mathbb C$.
Write $d(X,Y)$ for the infimum of $\|T\|\|T^{-1}\|$ over all
isomorphisms of $X$ onto $Y$, with the convention $\inf\varnothing
=\infty$.

\begin{mainthm}
There are separable Banach spaces $X_A$ over $\K$, $A\subseteq\I$,
with normalized $1$-unconditional Schauder bases, satisfying the
following assertions.
\begin{enumerate}
\item For every $A,B\subseteq\I$ there are operators
$J:X_A\to X_B$ and $R:X_B\to X_A$ with
\[
             RJ=I_{X_A},\qquad \|J\|,\|R\|\le\sqrt2 .
\]
\item For $m(A,B)=\sup\big(\{1\}\cup(A\mathbin{\triangle} B)\big)$
one has
\[
                         d(X_A,X_B)=m(A,B).
\]
In particular $X_A\simeq X_B$ if and only if $A\mathbin{\triangle}B$
is finite.
\end{enumerate}
\end{mainthm}

Taking $A=\varnothing$ and $B=\I$ gives a negative answer with
unconditional bases on both sides. In the construction
$X_\varnothing$ is a coordinate subspace of $X_\I$.
The embedding in the other direction distributes each additional
coordinate equally over a finite set.

\subsection*{Outline}
For each $n$ we use infinitely many rows. Each row consists of $n$
copies of $\ell_2$, with one additional scalar if $n\in A$.
We put several diagonal weights on the resulting Hilbert space.
A simultaneous shift on the $n$ copies leaves room
for the scalar. Averaging at the vacated coordinates recovers it.
Both maps satisfy all the weighted estimates.

An isomorphism would have to meet a further condition. For large
$n$, simultaneous bounds on a map and an approximate inverse force
the compression to each copy of $\ell_2$ to be invertible. The
entries between different copies form a small operator after the
removal of finitely many columns. This leaves an excess of one
dimension on the side carrying the scalar.

\subsection*{Relation to the construction of Hamad}
For the sums of whole blocks in \cite[(10.1)]{H}, with $A,B$
infinite, $X[A]\embc X[B]$ holds exactly when $A\setminus B$ is
finite. Thus mutual complemented embeddability already forces
finite symmetric difference in that family. Here we retain every
summand and let membership of $n$ in $A$ decide only whether each
row of the $n$th summand carries an extra scalar. Lemma~\ref{lem:shift}
allows this scalar to be inserted complementably at uniform cost.

Two ideas from \cite{H} guide the proof of the lower bound.
First, the cutoffs and the sizes of the coordinate groups in
\cite[Section~8.1, (8.1)--(8.5)]{H} grow on separated scales.
In \eqref{eq:test} we assign a different number $L_j$ of rows
to each diagonal weight $D_j^a$. At that cardinality the $j$th
test determines the norm on the arrays of Lemma~\ref{lem:test}.
This recovers all the weighted bounds on the same row compression
of an operator in Lemma~\ref{lem:weights}.

Second, Hamad \cite[Theorems~10.1 and~10.2]{H} characterizes
complemented embeddings by controlling $I-S_iT_i$ on the blocks
and isomorphisms by also controlling $I-T_iS_i$ for the same maps.
The errors are uniformly bounded in the Hilbert space factorization
norm $\gamma_2$. Our rows are themselves Hilbert spaces, so
$\gamma_2$ on a row equals the operator norm. A uniform bound on
the errors would be automatic. In Proposition~\ref{prop:product}
we use tightness by support to prove that, for an isomorphism and
its inverse, both errors tend to zero along each $M_n$. This permits
the use of Lemma~\ref{lem:obstruction}. The proof is independent of
the graph estimate and the other results of \cite{H}.

\section{Several norms on one Hilbert space}\label{sec:hilbert}

Fix $n\in\I$, let $H=\ell_2(\N_0,\K)$, where $\N_0=\{0,1,\ldots\}$,
and put
\[
        H_n^a=\Big(\bigoplus_{v=1}^n H\Big)_2\oplus_2\K^a,
        \qquad a\in\{0,1\},\qquad \K^0=\{0\}.
\]
Write $|\,\cdot\,|$ for the Hilbert norm. For each ordered pair
$h=(v,u)$ of distinct indices in $\{1,\ldots,n\}$ define a
positive diagonal operator $D_h^a$ on $H_n^a$. Its entry at
position $s$ in the $r$th copy of $H$ is
\begin{equation}\label{eq:weights}
 d_{r,s}=
 \begin{cases}
  \sqrt n & r=v,\\
  q_s/\sqrt n & r=u,\\
  1 & r\notin\{v,u\},
 \end{cases}
 \qquad q_s=\max\{2^{-s/2},n^{-2}\}.
\end{equation}
The entry at the extra scalar is one. We suppress $n$ in $D_h^a$.
In particular
\begin{equation}\label{eq:bounds}
       \|D_h^a\|\le\sqrt n,\qquad \|(D_h^a)^{-1}\|\le n^{5/2}.
\end{equation}
We use the ordinary Hilbert operator norm for maps between these
spaces and write the weights explicitly.

\subsection{Complemented embeddings}

\begin{lemma}\label{lem:shift}
There are maps $U:H_n^1\to H_n^0$ and $V:H_n^0\to H_n^1$
with $VU=I_{H_n^1}$ such that for every $h$
\[
 |D_h^0 U z|\le\sqrt2\, |D_h^1 z|,
 \qquad |D_h^1 V y|\le \sqrt2\, |D_h^0 y|.
\]
The same estimates hold with all the weights replaced by one.
\end{lemma}

\begin{proof}
For $z=(x,t)$ put
\[
 (Uz)_{r,0}=t/\sqrt n,\qquad (Uz)_{r,s+1}=x_{r,s}.
\]
Define
\[
       Vy=\left((y_{r,s+1})_{r,s},\
                       n^{-1/2}\sum_{r=1}^n y_{r,0}\right).
\]
Clearly $VU=I_{H_n^1}$. On each copy of $H$ we have
$d_{r,s}/\sqrt2\le d_{r,s+1}\le d_{r,s}$. At position zero,
\[
 \frac1n\sum_{r=1}^n d_{r,0}^2
   =\frac1n\sum_{r=1}^n d_{r,0}^{-2}
   =\frac{n+n^{-1}+n-2}{n}\le2 .
\]
The first mean is the squared norm of the map inserting $t$.
By Cauchy--Schwarz the second bounds the squared norm of the
functional recovering $t$ on the weighted first coordinates.
The remaining coordinates are orthogonal to these in every norm
under consideration. The unweighted maps have norm one.
\end{proof}

\subsection{The obstruction to an isomorphism}

\begin{lemma}\label{lem:obstruction}
Let $C\ge1$ and $\varepsilon\ge0$. If
$\varepsilon+C^2/n<1$, there are no operators
$T:H_n^1\to H_n^0$ and $S:H_n^0\to H_n^1$ with
$\|T\|,\|S\|\le C$ satisfying both
\begin{equation}\label{eq:conjugates}
 \|D_h^0 T(D_h^1)^{-1}\|\le C,\qquad
 \|D_h^1 S(D_h^0)^{-1}\|\le C\qquad\text{for every }h
\end{equation}
and
\begin{equation}\label{eq:approx}
 \|I_{H_n^1}-ST\|\le\varepsilon,\qquad
 \|I_{H_n^0}-TS\|\le\varepsilon .
\end{equation}
\end{lemma}

\begin{proof}
Suppose such maps exist. Write
\[
 (T(x,t))_v=\sum_{u=1}^n T_{vu}x_u+b_vt,\qquad
 Sy=\left(\left(\sum_{u=1}^n S_{vu}y_u\right)_{v=1}^n,\
                                  \sum_{u=1}^n c_u y_u\right),
\]
where $b_v\in H$ and $c_u\in H^*$. Put $Q=\operatorname{diag}(q_s)$
on $H$. Restrict the input in \eqref{eq:conjugates} to copy $u$
and project the output onto copy $v$, taking $h=(v,u)$. Thus
\begin{equation}\label{eq:entry}
 |T_{vu}x|,\ |S_{vu}x|\le (C/n)|Qx|\qquad(v\ne u).
\end{equation}
Compress $ST$ to copy $v$. The intermediate space $H_n^0$ has
exactly $n-1$ other copies, so \eqref{eq:entry} gives
\begin{equation}\label{eq:left}
 \|I_H-S_{vv}T_{vv}\|\le\varepsilon+(n-1)C^2/n^2 .
\end{equation}

For $TS$ the intermediate space also contains the scalar. We
estimate all the other coordinates together. Put
$W_v=(\bigoplus_{r\ne v}H)_2\oplus_2\K$ and define
\[
 R_v:W_v\to H,\quad R_v(x,t)=\sum_{r\ne v}T_{vr}x_r+b_vt,
 \qquad
 J_v:H\to W_v,\quad J_v y=((S_{rv}y)_{r\ne v},c_v y).
\]
Choose $u\ne v$. For $h=(v,u)$ the weights on $W_v$ are at
most one and the output weight on copy $v$ is $\sqrt n$.
Thus \eqref{eq:conjugates} for $T$ gives $\|R_v\|\le C/\sqrt n$.
For $h=(u,v)$ the input weights on copy $v$ are at most
$1/\sqrt n$ and the output weights on $W_v$ are at least one.
Applying \eqref{eq:conjugates} to $S$ gives $\|J_v\|\le C/\sqrt n$.
Since $(TS)_{vv}=T_{vv}S_{vv}+R_vJ_v$, we obtain
\[
              \|I_H-T_{vv}S_{vv}\|\le\varepsilon+C^2/n<1 .
\]
Both products of $T_{vv}$ and $S_{vv}$ are invertible, so
$T_{vv}$ is invertible. Using
$T_{vv}^{-1}=(S_{vv}T_{vv})^{-1}S_{vv}$ and \eqref{eq:left},
for $D=\bigoplus_{v=1}^n T_{vv}$ on $H_n^0$ we have
\begin{equation}\label{eq:inverse}
 \|D^{-1}\|\le\frac{C}{1-\varepsilon-(n-1)C^2/n^2}
                       <\frac{n^2}{C}.
\end{equation}
The strict inequality uses $1-\varepsilon>C^2/n$.

Let $P$ be the projection in $H$ onto the coordinates
$s\ge\lceil 4\log_2 n\rceil$. Define $E$ on $H_n^0$ by
$E_{vv}=0$ and $E_{vu}=T_{vu}P$ for $v\ne u$. Since
$QP=n^{-2}P$, each entry has norm at most $C/n^3$. Hence
\[
 |Ex|^2\le n\left(\frac{C}{n^3}\sum_{u=1}^n|x_u|\right)^2
            \le (C/n^2)^2 |x|^2 .
\]
By \eqref{eq:inverse}, $\|D^{-1}E\|<1$, so $D+E$ is invertible.

The map $L:H_n^1\to H_n^0$, $L(x,t)=(D+E)x$, is onto with a
one-dimensional kernel. The difference $F=T-L$ has finite rank,
since it uses only the scalar and the ranges of $I_H-P$ in the
$n$ copies. If $\dim\ran F=d$, then $L^{-1}(\ran F)$ has
dimension $d+1$. Its image under $T=L+F$ is contained in $\ran F$.
This contradicts injectivity of $T$, which follows from the first
inequality of \eqref{eq:approx}.
\end{proof}

\section{The Banach spaces}\label{sec:spaces}

\subsection{The scalar basis}

Let $(g_k)_{k\ge1}$ be the normalized basis of Gowers' real
unconditional space $G$ \cite{Gh}, with an equivalent
$1$-unconditional norm. The property we use is that no two
infinite-dimensional subspaces of $G$ with disjoint supports
are isomorphic. This is tightness by support, see
\cite[Definition~1.1 and Theorem~2.4]{MP}.

Let $Z$ be the completion of $c_{00}(\K)$ for the norm
\begin{equation}\label{eq:cube}
       \Big\|\sum_k a_k e_k\Big\|_Z
          =\Big\|\sum_k |a_k|^3 g_k\Big\|_G^{1/3}.
\end{equation}
This is a norm since it is the supremum of the weighted
$\ell_3$ seminorms with weights $(|f(g_k)|)_k$, $f\in B_{G^*}$,
by unconditionality. Its unit vectors are normalized and
$1$-unconditional. We use the estimate
\begin{equation}\label{eq:upper}
           \Big\|\sum_k a_k e_k\Big\|_Z
                     \le\Big(\sum_k|a_k|^3\Big)^{1/3}.
\end{equation}

\begin{lemma}\label{lem:tight}
Let $(k_j)$ be strictly increasing and let $(w_j)$ be nonzero
finitely supported vectors of $Z$ with pairwise disjoint supports.
If
\[
           \{k_j:j\ge1\}\cap\bigcup_j\supp w_j=\varnothing,
\]
then $(w_j)$ and $(e_{k_j})$ are inequivalent.
\end{lemma}

\begin{proof}
Put $v_j=\sum_l |w_j(l)|^3g_l$. For finitely supported real
$(a_j)$, disjointness and unconditionality give
\[
 \Big\|\sum_j a_j v_j\Big\|_G
     =\Big\|\sum_j |a_j|^{1/3} w_j\Big\|_Z^3.
\]
The same identity holds for $g_{k_j}$ and $e_{k_j}$.
Equivalence in $Z$ would give equivalent sequences in $G$
on disjoint supports. This argument also applies when $\K=\mathbb C$,
since the resulting equivalence in $G$ uses real scalars.
\end{proof}

\subsection{Tests at separated cardinalities}

Partition $\N$ into infinite sets $M_n$, $n\in\I$. For each $n$
enumerate the ordered pairs in \eqref{eq:weights} as
$h_1,\ldots,h_{n(n-1)}$ in lexicographic order. In the definition
of the $n$th summand write
\[
               L_j=n^{18j},\qquad D_j^a=D_{h_j}^a .
\]
For a finitely supported family $x=(x_k)_{k\in M_n}$ with
$x_k\in H_n^a$, call $x_k$ the $k$th row. Set
\begin{align}
 p_n(x)&=\Big\|\sum_{k\in M_n}|x_k|e_k\Big\|_Z,\notag\\
 p_{n,j}^a(x)&=L_j^{-1/2}
      \sup_{\substack{F\subset M_n\\ \#F\le L_j}}
                       \sum_{k\in F}|D_j^a x_k|,\label{eq:test}\\
 \|x\|_{n,a}&=\max\{p_n(x),\,\max_{1\le j\le n(n-1)}
                                           p_{n,j}^a(x)\}.\notag
\end{align}
Denote the completion by $Y_n^a$. For each fixed $n$ we have
\begin{equation}\label{eq:local}
       p_n(x)\le\|x\|_{n,a}\le K_n p_n(x),\qquad
       K_n=\sqrt{n L_{n(n-1)}} .
\end{equation}
Indeed, $\sup_k |x_k|\le p_n(x)$, and
$p_{n,j}^a(x)\le\sqrt{nL_j}\sup_k|x_k|$. On a single row the
norm is exactly the Hilbert norm since $\sqrt{n/L_j}\le1$.

The following equality allows a different vector in every row.
This will give estimates in operator norm on the whole Hilbert
space of a row.

\begin{lemma}\label{lem:test}
Suppose $F\subset M_n$, $\#F=L_j$, and $x$ is supported on $F$
with $|D_j^a x_k|=1$ for each $k\in F$. Then
\[
                         \|x\|_{n,a}=\sqrt{L_j}.
\]
\end{lemma}

\begin{proof}
The $j$th test equals $\sqrt{L_j}$. By \eqref{eq:bounds},
$|x_k|\le n^{5/2}$, so \eqref{eq:upper} gives
$p_n(x)\le n^{5/2} L_j^{1/3}\le\sqrt{L_j}$. For $i\ne j$ we
have $|D_i^a x_k|\le n^3$, whence
\[
 \frac{p_{n,i}^a(x)}{\sqrt{L_j}}
   \le n^3\frac{\min\{L_i,L_j\}}{\sqrt{L_iL_j}}
   =n^{3-9|i-j|}\le1 .
\]
\end{proof}

\subsection{The sums and the embeddings}

For $A\subseteq\I$ write $a_n=\mathbf 1_A(n)$ and define
\begin{equation}\label{eq:space}
                      X_A=\Big(\bigoplus_{n\in\I}Y_n^{a_n}\Big)_2 .
\end{equation}
We use $b_n=\mathbf 1_B(n)$ for a second set $B$.
All the norms in \eqref{eq:test} are monotone in the moduli of
the scalar coordinates, and finitely supported scalar arrays are
dense by \eqref{eq:local} and \eqref{eq:space}. The scalar unit
vectors therefore form a normalized $1$-unconditional Schauder
basis in any enumeration.

\begin{proposition}\label{prop:emb}
Part~{\rm(1)} and the upper bound in part~{\rm(2)} of the Main
Theorem hold for the spaces \eqref{eq:space}.
\end{proposition}

\begin{proof}
A map between row spaces with bound $C$ in the ordinary Hilbert
norm and in every corresponding weighted norm induces, by applying
it in each row, a map of norm at most $C$ between the corresponding
summands. This follows term by term in \eqref{eq:test}.

For $a_n=b_n$ use the identity. For $(a_n,b_n)=(0,1)$ use
inclusion and coordinate projection. For $(a_n,b_n)=(1,0)$ use
$U,V$ from Lemma~\ref{lem:shift}. Their direct sums give the
required $J$ and $R$.

For the upper bound on the distance assume $m(A,B)<\infty$.
There is a bijection from $H_n^1$ to $H_n^0$ obtained by
inserting the scalar at position zero of the first copy of $H$
and shifting that copy forward by one, leaving the other copies
fixed. It is an unweighted isometry. The ratio of the two weights
on each matched pair of coordinates lies in $[1/\sqrt n,\sqrt n]$.
Indeed $d_{1,0}\in[1/\sqrt n,\sqrt n]$ and
$d_{1,s+1}/d_{1,s}\in[1/\sqrt2,1]$. Thus the map and its inverse
have bounds $\sqrt n$ in every weighted norm. Use this bijection
or its inverse on the summands in $A\mathbin{\triangle} B$ and the
identity elsewhere. Both global norms are at most $\sqrt{m(A,B)}$.
\end{proof}

\section{Diagonal compressions}\label{sec:diag}

For $k\in M_n$ let $\iota_k^A:H_n^{a_n}\to X_A$ be insertion in
row $k$ and $\pi_k^A:X_A\to H_n^{a_n}$ extraction of that row.
Both have norm one. Write $P_k^A=\iota_k^A\pi_k^A$ and, for
$T:X_A\to X_B$, put
\[
           T_k=\pi_k^B T\iota_k^A:H_n^{a_n}\longrightarrow H_n^{b_n}.
\]
Thus $\|T_k\|\le\|T\|$. We first recover the weighted bounds and
then prove the product formula.

We use the following elementary estimate. If $(P_i)_{i=1}^r$
and $(Q_i)_{i=1}^r$ are coordinate projections with disjoint
supports within each family, in the domain and range of $T$
respectively, then
\begin{equation}\label{eq:average}
        \Big\|\sum_{i=1}^r Q_i T P_i\Big\|\le\|T\| .
\end{equation}
Indeed, for independent symmetric signs $\varepsilon_i$ the sum
is the expectation of
$(\sum_i\varepsilon_i Q_i)T(\sum_i\varepsilon_i P_i)$,
and the two outer factors are contractions.

\begin{lemma}\label{lem:weights}
For every bounded $T:X_A\to X_B$ and each fixed $n$, all but
finitely many $k\in M_n$ satisfy
\begin{equation}\label{eq:recovered}
 \|D_h^{b_n} T_k (D_h^{a_n})^{-1}\|\le\|T\|
                       \qquad\text{for every ordered pair }h .
\end{equation}
\end{lemma}

\begin{proof}
Fix $h=h_j$. If the inequality fails on a set $F$ of $L_j$ rows,
choose $x_k$ in each of these rows such that
\[
       |D_j^{a_n}x_k|=1,\qquad |D_j^{b_n}T_kx_k|>\|T\| .
\]
By Lemma~\ref{lem:test}, $x=\sum_{k\in F}\iota_k^A x_k$ has norm
$\sqrt{L_j}$. Apply \eqref{eq:average} with the projections onto
the rows of $F$. The $j$th test in the target gives
\[
 \|T\|\sqrt{L_j}
   \ge\Big\|\sum_{k\in F}\iota_k^B T_kx_k\Big\|_{X_B}
   \ge L_j^{-1/2}\sum_{k\in F}|D_j^{b_n}T_kx_k|
   >\|T\|\sqrt{L_j}.
\]
Thus fewer than $L_j$ rows fail for this pair. There are finitely
many pairs for fixed $n$.
\end{proof}

\subsection{Images of vectors in distinct rows}

Let $Q_{>m}^B$ denote the projection of $X_B$ onto the summands
in \eqref{eq:space} indexed by $l>m$. This cutoff concerns whole
summands, each of which contains infinitely many rows.

\begin{lemma}\label{lem:concentration}
Fix $n$, an infinite set $K\subseteq M_n$, unit vectors
$x_k\in H_n^{a_n}$ for $k\in K$, and a bounded operator
$T:X_A\to X_B$. Put $y_k=T\iota_k^A x_k$. Then
\begin{align}
  \lim_{\substack{k\to\infty\\k\in K}}|\pi_l^B y_k|
          &=0\qquad\text{for each row }l,\label{eq:onerow}\\
  \lim_{m\to\infty}\ \sup_{k\in K}\|Q_{>m}^B y_k\|_{X_B}
          &=0 .\label{eq:tails}
\end{align}
\end{lemma}

\begin{proof}
For any distinct $k_1,\ldots,k_r\in K$ and any signs,
\eqref{eq:local} and \eqref{eq:upper} give
\begin{equation}\label{eq:growth}
  \Big\|\sum_{i=1}^r\varepsilon_i y_{k_i}\Big\|_{X_B}
     \le\|T\|K_n r^{1/3}.
\end{equation}
Taking the expected square after projection onto row $l$ yields
\[
 \sum_{i=1}^r|\pi_l^B y_{k_i}|^2
       \le \|T\|^2 K_n^2 r^{2/3}.
\]
An infinite sequence of terms bounded below by a positive constant
would violate this estimate. This proves \eqref{eq:onerow}.

If \eqref{eq:tails} fails, there is an $\eta>0$ such that beyond
every cutoff some $y_k$ has tail norm greater than $2\eta$. Choose
successively distinct $k_i\in K$ and disjoint finite intervals
$I_i$ of summand indices so that
$\|Q_{I_i}^B y_{k_i}\|>\eta$, where $Q_{I_i}^B$ retains the
summands in $I_i$. At each step take the next cutoff beyond the
previous interval and far enough that the tails of all previously
chosen vectors have norm less than $\eta$. Then truncate the newly
chosen tail to a finite interval. For any $r$, the outer
$\ell_2$-sum and \eqref{eq:average} give
\[
 \eta\sqrt r
   \le \Big\|\sum_{i=1}^r Q_{I_i}^B y_{k_i}\Big\|_{X_B}
   \le \|T\|\,\Big\|\sum_{i=1}^r\iota_{k_i}^A x_{k_i}\Big\|_{X_A}
   \le \|T\|K_n r^{1/3}.
\]
This is impossible for large $r$.
\end{proof}

\subsection{The diagonal of a product}

\begin{proposition}\label{prop:product}
For bounded operators $T:X_A\to X_B$ and $S:X_B\to X_A$ and
every fixed $n\in\I$,
\begin{equation}\label{eq:product}
       \lim_{\substack{k\to\infty\\ k\in M_n}}
            \|(ST)_k-S_k T_k\|=0 .
\end{equation}
\end{proposition}

\begin{proof}
The difference is $\pi_k^A S(I-P_k^B)T\iota_k^A$. If the
conclusion fails, choose $\delta>0$, an infinite $K\subseteq M_n$
and unit vectors $x_k\in H_n^{a_n}$ such that, for
$y_k=T\iota_k^A x_k$,
\begin{equation}\label{eq:return}
                |\pi_k^A S(I-P_k^B)y_k|>4\delta\qquad(k\in K).
\end{equation}
The vectors $x_k$ may vary with $k$.

Put $\eta=\delta/(1+\|S\|)$. By \eqref{eq:tails} fix $m\ge n$
with $\sup_{k\in K}\|Q_{>m}^B y_k\|<\eta$. Write $P_F^B$ for
the projection onto a set $F$ of rows. Starting with $r_0=0$,
choose $k_j\in K$, $k_j>r_{j-1}$, so that
\[
               \|P_{[1,r_{j-1}]}^B y_{k_j}\|<\eta .
\]
This is possible by \eqref{eq:onerow} and the triangle inequality.
Next choose $r_j\ge k_j$ with
$\|P_{(r_j,\infty)}^B y_{k_j}\|<\eta$, using density of the
finitely supported arrays. Let
\[
 F_j=\left((r_{j-1},r_j]\cap\bigcup_{l=2}^m M_l\right)
                    \setminus\{k_j\},\qquad
 z_j=P_{F_j}^B y_{k_j}.
\]
The sets $F_j$ are disjoint and avoid every $k_i$. The three
discarded parts give
$\|(I-P_{k_j}^B)y_{k_j}-z_j\|<3\eta$. Hence
\begin{equation}\label{eq:lowerrow}
                     |\pi_{k_j}^A S z_j|>\delta .
\end{equation}

For finitely supported scalars $(t_j)$ apply \eqref{eq:average}
to $T$ with source rows $\{k_j\}$ and target sets $F_j$.
For $S$ interchange the two families. We obtain
\begin{align}
 \Big\|\sum_j t_j z_j\Big\|_{X_B}
  &\le \|T\|K_n\Big\|\sum_j t_j e_{k_j}\Big\|_Z ,
          \label{eq:forward}\\
 \delta\Big\|\sum_j t_j e_{k_j}\Big\|_Z
  &\le \Big\|\sum_j t_j P_{k_j}^A S z_j\Big\|_{X_A}
   \le \|S\|\Big\|\sum_j t_j z_j\Big\|_{X_B}.
          \label{eq:back}
\end{align}
The first inequality of \eqref{eq:back} uses \eqref{eq:lowerrow}
in the single summand $Y_n^{a_n}$.

For an array $z$ in the summands indexed by $2,\ldots,m$ define
$\widehat z=\sum_k|\pi_k^B z|e_k$. There is a constant $C_m$
such that
\begin{equation}\label{eq:finite}
    C_m^{-1}\|\widehat z\|_Z\le\|z\|_{X_B}\le C_m\|\widehat z\|_Z .
\end{equation}
Indeed, if $z^{(l)}$ denotes summand $l$, then
$p_l(z^{(l)})$ is the norm of the restriction of $\widehat z$ to
$M_l$. Consequently
\[
 \max_{2\le l\le m}p_l(z^{(l)})\le\|\widehat z\|_Z
             \le\sum_{l=2}^m p_l(z^{(l)}).
\]
By \eqref{eq:local} and Cauchy--Schwarz we can take
$C_m=\sqrt{m-1}\max_{2\le l\le m}K_l$. This constant is fixed
before the sequence $(z_j)$ is chosen.

Put $w_j=\widehat{z_j}$. Disjointness gives
$\widehat{\sum_j t_j z_j}=\sum_j |t_j|w_j$. By
\eqref{eq:forward}--\eqref{eq:finite} and unconditionality in $Z$,
$(w_j)$ is equivalent to $(e_{k_j})$. Since $\supp w_j\subseteq F_j$,
this contradicts Lemma~\ref{lem:tight}.
\end{proof}

\section{Proof of the Main Theorem}

\begin{proof}
By Proposition~\ref{prop:emb} it remains to prove the lower
bound on the distance. Suppose $T:X_A\to X_B$ is an isomorphism
onto $X_B$. Rescale $T$ and put $S=T^{-1}$ so that
\[
                      \|T\|=\|S\|=C .
\]
Take any $n\in A\mathbin{\triangle} B$. Interchanging the spaces
and the two operators if necessary, suppose $n\in A\setminus B$.
For this fixed $n$, Lemma~\ref{lem:weights} applied in both
directions gives \eqref{eq:conjugates} for $T_k,S_k$ outside a
finite subset of $M_n$. By Proposition~\ref{prop:product} applied
to $ST$ and $TS$ we have, along $M_n$,
\[
           \|I_{H_n^1}-S_kT_k\|\longrightarrow0,\qquad
           \|I_{H_n^0}-T_kS_k\|\longrightarrow0 .
\]
If $C^2<n$, take $0<\varepsilon<1-C^2/n$. Choose one $k$ for
which all the weighted bounds hold and both errors are at most
$\varepsilon$. The ordinary Hilbert operator norms of the
compressions are at most $C$, contradicting
Lemma~\ref{lem:obstruction}.

Thus every index of disagreement is at most $C^2$, the distortion
of the original isomorphism. Since $C^2\ge1$ we have
$m(A,B)\le C^2$. Taking the infimum proves the lower bound.
\end{proof}

\begin{remark}
To obtain explicitly a continuum of pairwise non-isomorphic spaces,
partition $\I$ into infinite sets $I_j$, $j\ge1$, and take
$A=\bigcup_{j\in J} I_j$ for $J\subseteq\N$. Distinct choices
give infinite symmetric difference. All the corresponding spaces
are coordinate subspaces of $X_\I$.
\end{remark}

\section*{Acknowledgment}
GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to
providing the prompts. The author contributed no original mathematical
work or text.


\begin{thebibliography}{99}

\bibitem{FG}
V.~Ferenczi and E.~M. Galego,
\emph{Some results on the Schroeder--Bernstein property for separable
Banach spaces},
Canad. J. Math. \textbf{59} (2007), 63--84.

\bibitem{Gh}
W.~T. Gowers,
\emph{A solution to Banach's hyperplane problem},
Bull. London Math. Soc. \textbf{26} (1994), 523--530.

\bibitem{Gsb}
W.~T. Gowers,
\emph{A solution to the Schroeder--Bernstein problem for Banach spaces},
Bull. London Math. Soc. \textbf{28} (1996), 297--304.

\bibitem{H}
S.~Hamad,
\emph{Representing subspaces by subsequences of one unconditional basis},
Hexagon preprint, December 28, 2026,
\href{https://hexagonmath.org/2612.09970v3}{hexagon:2612.09970v3}.

\bibitem{MP}
A.~Manoussakis and A.~Pelczar-Barwacz,
\emph{Operators in tight by support Banach spaces},
J. London Math. Soc. (2) \textbf{93} (2016), 464--480.
See also \href{https://arxiv.org/abs/1504.02701v2}{arXiv:1504.02701v2}.

\end{thebibliography}
\end{document}